\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}

\title{Reduced Words and Deterministic Mixing Bounds for Rubik's Cube}
\author{\href{https://orcid.org/0009-0002-7614-381X}{Christopher D. Long}}
\date{2 January 2027}
\hypersetup{pdftitle={Reduced Words and Deterministic Mixing Bounds for Rubik's Cube},pdfauthor={Christopher D. Long}}
\begin{document}
\maketitle
\begin{abstract}
For a Rubik's Cube scramble with one step of face memory, we locate the first crossing of total variation distance $1/4$ between moves 18 and 46. The proof uses two different consequences of collisions of reduced words. Short geodesics constrain a stopped distribution whose subsequent evolution admits a spectral bound. Groups of words forced to coincide improve lower bounds from signed edge colorings. We give rational certificates at moves 46, 50 and 55 and count all reduced returns through length twenty. At move twenty the normalized second moment exceeds $2.324$, precluding a proof by the usual second moment inequality. The exact first crossing remains open.
\end{abstract}

\section{The walk and the results}
Two different sequences of face turns can leave the same Rubik's Cube position. Removing immediate cancellations and putting commuting turns in a fixed order removes some of this redundancy, as in the pruning rules of Korf \cite{korf}. The remaining collisions affect both tails of the endpoint distribution. We use them to bound the mass that can be spread across distinct positions and the mass that must accumulate on the same position.

For independent turns, projected distances \cite{qry} and solution counts \cite{qu} give statistical bounds on mixing. The diameter computation \cite{counts} answers a different question. It guarantees a short representative of each position but does not control the probability carried by all its representatives.

Start with the solved cube and choose a uniform face. Each subsequent face is opposite the preceding one with probability $r$ and is each of the four adjacent faces with probability $(1-r)/4$. Take independent uniform nonidentity powers. As in \cite{memory} we use
\[
 44x^4-100x^3+43x^2+10x-1=0,\qquad .8548<x<.8549,
 \qquad r=(2x^2-x-1)/(4x-6).
\]
This choice minimizes the asymptotic root rate within the symmetric family with one step of memory. Write $Q$ for the face transition matrix and $N=8!12!3^7 2^{10}$, let $p_n$ be the endpoint law and let $d_n$ be its total variation distance to the uniform law. Write $D_n$ for the distance with the next scheduled face included, against uniform product measure. The latter chain is Markov and preserves that measure, so $d_{n+j}\le D_n$ for every $j\ge0$.

\begin{theorem}\label{main}
For the rule above, $d_n>1/4$ through move 17. Moreover,
\begin{align*}
 d_{18}&>.197536,&d_{19}&>.124761,&d_{20}&>.098268,\\
 D_{46}&<.249,&D_{50}&<.212,&D_{55}&<.184 .
\end{align*}
In particular $18\le\min\{n:d_n\le1/4\}\le46$. The normalized second moment satisfies $N\sum_g p_{20}(g)^2>2.324$.
\end{theorem}
The upper bounds use the uniform-face spectral input of Qu \cite[Theorem 1]{qu}, the face-memory extension in \cite[Section 3]{memory} and the exact sphere sizes through distance 15 in \cite{counts}. Our counts through distance ten supply additional restrictions on which reduced words can be selected as shortest paths. No estimate of a larger sphere or statistical observation enters the proof. The upper bounds also apply to every later cube marginal, with no monotonicity assumption on $d_n$.

For finite arithmetic put $r_0=15244422559009/10^{14}$. The root lies between $.854803240025014$ and $.854803240025016$, giving $|r-r_0|<2\cdot10^{-15}$. We use $r_0$ in the counts of probability mass. A coupling costs less than $10^{-12}$ through move 55. For the second moment we use instead that each positive path probability through move twenty changes by a factor between $(1-2\cdot10^{-14})^{19}$ and $(1+2\cdot10^{-14})^{19}$.

\section{Short words and identity returns}
Combine turns on the same axis in $C_4\times C_4$, removing identities and repeating until adjacent axes differ. The result is a word in the free product of the three axis groups. A nonidentity block has one letter if one face turns and two if both turn. With $l$ letters and $b$ doubles there are
\[
 M_{lb}=\tfrac32 12^{l-2b}18^b\binom{l-b}{b}\quad(l>0),\qquad M_{00}=1
\]
words. At a given time each specified word of this type has the same probability by \cite[Proposition 7]{memory}. We count words with different normal forms, even when they agree on the physical cube.

Write $w_n(l,b)$ for the probability of a particular word in this class under $r_0$. The recurrence in Section~\ref{rec}, without stopping, also computes these probabilities. The sum of $(w_n(l,b)-1/N)_+$ over all words bounds $d_n$ at $r_0$ from below, since merging words cannot decrease the total positive excess. The sum exceeds $.55065$ at seventeen, while the number of possible words through sixteen is below $.035N$. The coupling allowance proves the first assertion of Theorem~\ref{main}.

\begin{proposition}\label{census}
Among the $244\,686\,773\,808$ ten-letter words there are $42\,253\,842\,672$ ordered pairs of distinct words with equal endpoints. The number of nonempty reduced words returning to the identity at each indicated length is given below.
\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$l$&Returns&$l$&Returns&$l$&Returns\\\midrule
6&$0$&11&$7\,584$&16&$22\,262\,754$\\
7&$0$&12&$59\,646$&17&$81\,998\,112$\\
8&$18$&13&$183\,360$&18&$446\,920\,212$\\
9&$48$&14&$1\,158\,072$&19&$1\,798\,527\,216$\\
10&$3\,276$&15&$3\,942\,816$&20&$9\,445\,214\,022$\\
\bottomrule
\end{tabular}
\end{center}
\end{proposition}
\begin{proof}
For each endpoint, tabulate words of length at most ten by $(l,b)$ and their exact first and last blocks. Multiply counts in pairs, subtracting the diagonal within each entry. The file \texttt{data10} records the resulting counts by the two types, whether the first axes agree and whether the last axes agree. We also record the subset with first blocks different and last blocks different. If one word is empty we record instead whether the other's first and last axes agree.

To count returns at length $l$, cut at $\lfloor l/2\rfloor$ letters and invert the first part. The two parts now have equal endpoints. At a block boundary their first axes differ. Inside a double their first blocks are single turns of opposite faces. Count the former pairs in full and the latter with weight $1/2$, adding one double to their joint type. Indeed either order of the split double reconstructs the same word. The factor also keeps the statistic invariant under exchange of the two faces. A missing part is handled as a block boundary.

Here are details of the exhaustive computation. Represent a slot by its coordinate signs and, for edges, the missing axis. For each corner retain its destination and the new axis of its sticker on axis zero. The other axes are fixed by the parity of the sign changes, since the cubie motion preserves orientation. For each edge retain the destination and whether its two axes in cyclic order have been exchanged. A quarter turn toggles this bit on affected edges. These data determine all moving stickers.

The 48 signed coordinate permutations act by conjugation, reversing powers for reflections. Enumerate one prefix per orbit up to the first complete block reaching at least four letters. At each node take one next block per stabilizer orbit and multiply the weight by the orbit size. Count shorter nodes separately. Continue each retained prefix by all possible suffixes. For an orbit of prefixes of size $h$, each such extension is averaged over all 48 symmetries with weight $h/48$ per image. This restores every word exactly once because a symmetry gives a bijection on allowed suffixes and exactly $48/h$ symmetries carry the prefix to each image.

Keep only images whose corner permutation is least in its orbit. There are 984 representative permutations. Multiply the results at each such permutation by its orbit size, since every reported aggregate is invariant under conjugation. The program partitions the records into files and sorts on the complete endpoint key. No hash equality is used to identify positions. The run produced $6\,845\,883\,297$ records. Counts recover every $M_{lb}$ and every sphere through ten in \cite{counts}. Ordered pair totals fit in 128 bits since they are bounded by the square of the number of words through ten.
\end{proof}

\paragraph{Independent checks.}
A separate program uses permutations of all 48 moving stickers without symmetry reduction. It reproduces all pair entries with both lengths at most five and all return counts through ten. For a second check take independent uniform turns, allowing immediate repeats. Let $H_k(l,b)$ count histories reaching a specified reduced word. Start with unit mass at the empty word. If $H=H_k$, the next count is
\[
 H_{k+1}(l,b)=12H(l+1,b)+
 \begin{cases}
 H(l-1,b)+2H(l,b)+3H(l+1,b+1)&\text{last single},\\
 2H(l-1,b-1)+4H(l,b)&\text{last double}.
 \end{cases}
\]
At the empty word it is $18H(1,0)$. These follow by undoing the last turn. The two expressions agree whenever both are possible, as checked through time twenty. For each $0\le i,j\le10$, sum $H_i H_j$ over the equal-endpoint pairs including the diagonal. Inversion of the first history gives the same answer as summing $H_{i+j}$ over identity words including the empty word. This checks the aggregate counts at full depth using the same enumeration. It does not independently regenerate every deep entry.

\section{Restoring common blocks}
Call a pair local if its words are distinct, agree on the cube, and have at most ten letters each after deleting the longest common prefix of whole blocks followed by the longest common suffix of the remainders. Locality allows arbitrarily long common ends. Let $T_{ij}$ be the count of ordered local pairs of types $i,j$ through length twenty.

\begin{lemma}\label{extend}
The subset counts of Proposition~\ref{census} determine $T$.
\end{lemma}
\begin{proof}
Write the words as $P U S$ and $P V S$ after the prescribed deletions. If both cores are nonempty, their first blocks differ and their last blocks differ. The last axis of a nonempty $P$ has two choices when the first axes agree and one otherwise. The first axis of a nonempty $S$ has the analogous choices at the other end. For each allowed end axis use $M_{lb}/3$ for the specified type of that extension. An empty extension contributes one. Types add under these concatenations.

Suppose one core is empty and denote the other by $Z$. If $S$ is empty, $P$ need only avoid the first axis of $Z$ at the join. Otherwise $S$ must start off the last axis of $Z$, and its first block must differ from the first block of $Z$ to enforce maximality of $P$. A nonempty $P$ must end off both initial axes of $Z,S$. When the end axes of $Z$ agree this gives two choices for the initial axis of $S$ and one for the final axis of $P$. When they differ, one allowed axis of $S$ coincides with the initial axis of $Z$. For that choice exclude the exact first block of $Z$. Among words of type $(l,b)$ starting on a fixed axis, the fraction starting with a specified double is $b/(9(l-b))$, and for a specified single it is $(l-2b)/(6(l-b))$. The fraction of these identity cores $Z$ of type $(k,c)$ beginning with a double is $c/(k-c)$ by averaging over all cyclic rotations of the blocks, which preserve reduction when the end axes differ. These rules exhaust the possible joins. Each pair has a unique deletion, giving the assertion.
\end{proof}
As a check, restricting both resulting lengths to at most ten reproduces all entries of the full pair table after summing over the axis flags.

\section{What the collisions cost in total variation}
For each word $u$ write $w_u$ for its probability at time $n$ with $r_0$ and $a_u=\min(1,Nw_u)$. Let $S_u$ be the sum of all $a_v$ at the same endpoint and $s_u$ the sum for $u$ and its local neighbors only. Write $f(t)=(1-1/t)_+$ for $t>0$, $f(0)=0$. Then the distance for $r_0$ is
\begin{equation}\label{cost}
 d_n^0=B+C+R,\quad B=\sum_u(w_u-1/N)_+,\quad
 C=\frac1N\sum_u a_u f(s_u),\quad
 R=\frac1N\sum_u a_u\{f(S_u)-f(s_u)\}.
\end{equation}
Indeed capping leaves endpoint deficits unchanged. Its removed mass is $B$ and the remaining excess at an endpoint of capped load $S$ is $Sf(S)/N$. Both $C$ and $R$ are nonnegative. Local neighborhoods need not be equivalence classes.

\begin{proposition}\label{envelope}
For type $i$ put $J_i=\sum_j T_{ij}a_j/M_i$, where $a_j$ is the load of one word of type $j$. For $a\in[0,1]$ set $t=1+\sqrt{1-a}$. Then
\[
 C\le\frac1N\sum_i M_i a_i F_{a_i}(J_i),\qquad
 F_a(y)=
 \begin{cases}y/t^2&a+y\le t,\\1-1/(a+y)&a+y>t.\end{cases}
\]
\end{proposition}
\begin{proof}
The line through zero is tangent to the positive branch at $a+y=t$, since $t^2-2t+a=0$. It majorizes the function up to the contact point. Beyond it the function is concave. This is the least concave majorant on $y\ge0$ by interpolation. Apply Jensen within each type to the neighbor load, whose mean is $J_i$.
\end{proof}

The table gives strict upper bounds computed with the recurrence of \cite{memory}, the pair table and Lemma~\ref{extend}. The last column uses unrounded values. The computation compares the branch threshold by squaring after the sign test, and rounds only the square root in the denominator of the line down to a multiple of $10^{-15}$.
\begin{center}
\begin{tabular}{rrrr}
\toprule
$n$&$B$&$C$&$B+C$\\\midrule
18&.118690&.118147&.236836\\
19&.023755&.048034&.071789\\
20&.004593&.013686&.018278\\\bottomrule
\end{tabular}
\end{center}
\section{What the signed edges can certify}\label{signed}
Color each edge cubie by the axis absent from its home slot. Retain also its orientation in the cyclic ordering of the two present axes, starting just after the absent axis in a fixed cyclic order of all three. An affected quarter turn reverses this order. At stationarity there are $12!/(4!)^3=34650$ colorings each with $2048$ even orientation masks. The fibers have common size $K=N/(34650\cdot2048)$ since edge orientation has even parity and corner permutation parity can match either edge parity.

\begin{proposition}\label{signs}
The lower column bounds $d_n$ from below. If each word may instead be assigned to any cube with its specified signed coloring, there exist assignments with distance below the last column at each indicated time separately.
\begin{center}
\begin{tabular}{rrr}
\toprule
$n$&Lower bound&Attainable upper bound with free assignment in fibers\\\midrule
18&.195463&.201764\\
19&.124168&.124989\\
20&.098170&.098619\\\bottomrule
\end{tabular}
\end{center}
\end{proposition}
\begin{proof}
Give word $w$ load $a_w=\min(1,Nw_n(l,b))$. Capping leaves the shortfall in every bin unchanged. Let $z(w)$ be its signed coloring. By convexity the desired lower bound at $r_0$ is
\begin{equation}\label{short}
 N^{-1}\sum_z\bigg(K-\sum_{z(w)=z}a_w\bigg)_+ .
\end{equation}
For the opposite direction place the loads within each fiber in decreasing order, always in a least loaded bin. Choose $t\in(0,1]$ with at most $K$ loads strictly greater than $t$. Write $m$ and $\mu$ for the minimum and mean final load there. The maximum is at most $\max(1,m+t)$, since each load greater than $t$ went into an empty bin. If the loads straddle one, interpolate $(1-y)_+$ by the chord on $[m,m+t]$. The mean shortfall is at most $(1-m)(m+t-\mu)/t$. Maximizing this quadratic in $m$ shows that the excess over $(1-\mu)_+$ is at most
\begin{equation}\label{chord}
 \frac{(t-|1-\mu|)_+^2}{4t}.
\end{equation}
Without straddling there is no excess.

Here are details of the integer calculation. Let $A_{l,b,a}(z)$ count normal words ending at $z$ with last axis different from $a$, including the empty word for all three choices of $a$ at its home coloring. For each candidate final axis $i$, sum $A_{l-1,b,i}(s^{-1}z)$ over its six singles $s$ and $A_{l-2,b-1,i}(s^{-1}z)$ over its nine doubles. Negative indices contribute zero. Sum the results over $i\ne a$ for the next array and over all $i$ for the load calculation. The inverse sets are the same. Signed permutations of the three axes act on slots and on the missing colors, permuting the orientation bits since home and current orders change together. The implementation uses 782 unsigned orbit representatives and all 2048 masks for each, transporting the forbidden axis too. The totals for every $(l,b)$ agree with $M_{lb}$.

The program rounds loads up to multiples of $10^{-14}$ and uses the smallest admissible $100t$ among $1,2,4,6,10,14,20,30,50,100$. In \eqref{chord} it rounds $(t-|1-\mu|)_+/t$ up to a millionth in one factor and the resulting total per fiber up in load units. The three values of \eqref{short} before coupling begin $.19546390,.12416873,.09817082$. Increasing loads decreases the lower bound. Restoring the exact loads in the constructed assignments increases total shortfall by at most $10^{-14}\sum_{l\le20,b}M_{lb}/N<1.2\cdot10^{-11}$. The table includes this and coupling.
\end{proof}
Conversely, assignment to one cube per fiber gives distance at least $1-1/K$. These constructions preserve the specified data only. Imposing the group multiplication law can change the answer.

\section{Disjoint sets of words ending at the same cube}
For $18\le n\le20$ put $h=n-10$. For each word of length at least $h$ take the shortest suffix of whole blocks reaching at least $h$ letters. Its length $l$ is $h$, or $h+1$ with initial block double. Group words by identical such suffix and identical prefix endpoint. Keep shorter words as singletons. These groups are disjoint, and all members of a group reach the same cube. Every pair in a group is local. Indeed, deleting the common prefix leaves the common suffix available unless deletion has entered that suffix in the shorter word. In this case the entire remainder of that word is a common suffix and the difference in lengths is at most ten.

For a group $A$ put $e(A)=(\sum_{u\in A}a_u-1)_+$. Then $P=N^{-1}\sum_A e(A)\le C$ by monotonicity of $f$. To compute $P$, for each prefix endpoint and next axis tabulate the multiset of types of all prefixes through ten that permit this axis. The empty prefix permits every axis. Discard singleton and empty multisets. This gives $228\,689$ different multisets with frequencies. For suffix type $(l,b)$ omit prefixes longer than $n-l$, add $(l,b)$ to the remaining types and compute $e(A)$. The number of suffixes per fixed initial axis is $M_{lb}/3$ for $l=h$ and $(M_{lb}/3)b/(l-b)$ otherwise.

The grouping strengthens \eqref{short}. Let $L_z$ be the sum of individually capped loads in the fiber, rounded up per word to units of $10^{-14}$. Call $z$ deficient when $L_z<K$. Then
\begin{equation}\label{gain}
 d_n^0\ge \frac1N\sum_z(K-L_z)_+
 +\frac1N\sum_{A:\ z(A)\ \mathrm{deficient}}e(A).
\end{equation}
To see this, cap the total of each group again at one. This preserves every endpoint deficit. In each deficient fiber the sum of the new loads is at most $L_z$ minus the indicated excesses. Now use convexity in each fiber.

For a lower bound on the second term use the minimum number of suffixes of the specified type leading to a deficient coloring over all starting signed colorings and initial axes. This works because $e(A)$ depends only on the multiset and the suffix type. To compute the minimum start with the deficiency indicator at length zero for every forbidden axis. From state $z$ sum over allowed initial blocks $s$, looking up the count at $s z$ with the axis of $s$ forbidden, length reduced by its size and double count reduced by its size minus one. Invalid indices contribute zero. In the final step prescribe the initial axis and require a double if $l=h+1$. Minimize after summation. The same 48 symmetries as in Section~\ref{signed} preserve the indicator and permute the forbidden axis. The totals are bounded by the number of words through eleven, within 64 bits.

Here are strict lower bounds. The last column includes the coupling charge and uses both terms in \eqref{gain} before rounding.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$n$&$P$&First term&Added term&$d_n$\\\midrule
18&.014142&.195463&.002072&.197536\\
19&.004000&.124168&.000593&.124761\\
20&.000521&.098170&.000097&.098268\\\bottomrule
\end{tabular}
\end{center}

\subsection{A second moment obstruction}
The signed-edge estimate sharpens what one can infer from the local pairs. At a uniformly sampled endpoint let $Y$ be the total capped load and put $d=d_n^0$. We have
\[
 \E Y=1-B,\qquad \E(1-Y)_+=d,\qquad \E|Y-1|=2d-B .
\]
Consequently $\E Y^2\ge (1-B)^2+4d(d-B)$ by Cauchy--Schwarz on $|Y-1|$. Subtract the diagonal and the local pairs from this lower bound. All other products can only increase on undoing the cap. At twenty the uncapped diagonal and local terms satisfy
\[
 N\sum_u w_u^2>.512632,\qquad N\sum_{i,j}T_{ij}w_iw_j>.851443 .
\]
The other ordered pairs contribute at least
\[
 (1-B)^2-\frac1N\sum_i M_i a_i^2-\frac1N\sum_{i,j}T_{ij}a_i a_j
       +4d(d-B)>.923362+4(.098268)(.098268-.004593).
\]
Here $d>.098268$ follows already before coupling in \eqref{gain}. Adding and using the multiplicative comparison proves the second moment assertion of Theorem~\ref{main}. Even an exact evaluation of the raw second moment would therefore fail to prove $d_{20}\le1/4$ by $d_n\le\frac12\sqrt{N\sum_g p_n(g)^2-1}$. The large second moment by itself does not rule out a quarter crossing.

\section{A power bound with a small prefactor}
Use complex $L^2$ of the uniform product space and restrict to total mean zero. Let $D$ act by the three-angle average for the scheduled face, diagonally in that face. Then $D=D^*$ and $3D^2=2D+I$ since $(I+3D)/4$ is a projection. The density transition is $T=QD$, since the turn is followed by the scheduling of the next face and both individual updates are self-adjoint. We need a finite power bound since a spectral radius alone would leave the effect of nonnormality uncontrolled.
\begin{lemma}\label{power}
For $k\ge4$, with $v=.45$, $u=.50$,
\[
 \|T^k\|\le B_k=1.17(.854804)^k+
             40\frac{u^{k+2}+v^{k+2}}{u^2-v^2}.
\]
\end{lemma}
\begin{proof}
The spectral argument of \cite[Section 3]{memory} bounds the radius by $x$ on functions of cube mean zero for each face. The remaining face contrasts have eigenvalues $(3r-1)/2,-r$, of modulus below $\delta=.272$. Put $[a,b]=\langle Da,b\rangle$. Then $T$ is self-adjoint for this form and $Q^2\le(1-\delta)Q+\delta I$ gives
\begin{equation}\label{basic}
 \|Ta\|^2\le(1-\delta)[a,Ta]+\tfrac{\delta}{3}(\|a\|^2+2[a,a]).
\end{equation}
For a nonreal eigenvalue the form vanishes on its eigenvectors, giving $|\lambda|^2\le\delta/3$. For $\lambda\le-v$ the coefficient of $[a,a]$ is negative. Since $D\ge-I/3$, this would give $\lambda^2\le\delta/9+(1-\delta)|\lambda|/3$, impossible. Thus all eigenvalues of modulus at least $v$ are positive and their eigenspaces are positive definite for the form by \eqref{basic}. They are pairwise orthogonal for the form and semisimple, since an eigenvector in the range of $T-\lambda I$ would be null.

For $a=\sum a_\lambda$ in their sum apply \eqref{basic} to successive inverse powers on this sum. The remainder $(\delta/3)^j\|T^{-j}a\|^2$ tends to zero by $\delta/3<v^2$. Summing gives
\begin{align*}
 J(\lambda)&=\frac{(1-\delta)\lambda+2\delta/3}{\lambda^2-\delta/3},\\
 \|a\|^2&\le\sum J(\lambda)[a_\lambda,a_\lambda],&
 \|Da\|^2&\le\sum\tfrac{J(\lambda)+2}{3}[a_\lambda,a_\lambda].
\end{align*}
With columns $U$ an orthonormal eigenbasis for the form on this sum, the dual columns are $DU$, since these are left eigenvectors and $U^*DU=I$. Rescaling the two sets of columns by the inverse square roots of the respective bounds gives contractions. Thus for the spectral projections $P_\lambda$,
\[
 \left\|\sum f(\lambda)P_\lambda\right\|
 \le\max_\lambda |f(\lambda)|\sqrt{J(\lambda)(J(\lambda)+2)/3}.
\]
For $|f(\lambda)|\le\lambda^k$ the right side is bounded by $1.17(.854804)^k$. Indeed $\lambda J'/J\ge-2\lambda^2/(\lambda^2-\delta/3)>-4$ on the interval, so the majorant increases and the multiplier at $.854804$ is below $1.17$.

For $|z|=s\in\{u,v\}$ and $\|a\|=1$ put $e=\|(z-T)a\|$. Then $|\Im z|\,|[a,a]|\le e$. If $e\le.05$, \eqref{basic} implies
\[
 (s-.05)^2\le\delta/3+.05(1-\delta)+((1-\delta)s+2\delta/3)|[a,a]|,
\]
forcing $|[a,a]|>.05$. In either case the resolvent norm is at most $20/|\Im z|$ off the real axis. Set
\[
 I(s)=\frac1{2\pi i}\int_{|z|=s} z^k(s^2-z^2)(z-T)^{-1}\,dz .
\]
Any pole on a circle is removable in the integrand. Since $|s^2-z^2|=2s|\Im z|$, we have $\|I(s)\|\le40s^{k+2}$. By residues,
\[
 T^k=\frac{I(u)-I(v)}{u^2-v^2}
       +\sum_{\lambda\ge v}\lambda^k
       \min\left(1,\frac{\lambda^2-v^2}{u^2-v^2}\right)P_\lambda .
\]
Inside the smaller circle the difference of the polynomial factors is constant, so this also handles all inner Jordan blocks. The two bounds give the lemma.
\end{proof}

\section{Stopping on a sphere of normal words}\label{rec}
For this recurrence alone write $P=15244422559009$, $R=10^{14}$, so $r_0=P/R$. Stop the reduced process on first reaching letter length 15, retaining hits at times $15+i$ for $0\le i\le7$. Up to the hit use $r_0$. Starting with the scheduling of the next face after the hit use $r$. Switch also on remaining paths after time 22. This changes the final law by less than $10^{-12}$.

A pattern $w$ lists the sizes of the blocks in order, each part 1 or 2. For a specified normal word of pattern $w$, let $p_{iw}$ denote its first-hit probability at $15+i$. The following recurrence computes it. At time $n$ use integer units with denominator $18(12R)^{n-1}$. Keep three coefficients $a,b,c$ per pattern for the joint mass of each specified normal word and the preceding raw face. The entries are for the single's face, its opposite and each outside face respectively. On a double the two faces on its axis have the same coefficient $a=b$. At the empty word use $c$ for each face.

Start at $(1)$ with $(1,0,0)$. From a nonempty pattern form
\[
 X=(a+b+2c)(R-P)+4Pc,\quad
 Y=4Pb+4c(R-P),\quad Z=4Pa+4c(R-P).
\]
Adding a new block of size one contributes $X$ to the new $a$. For a last single add $2Y$ to $a$ for an unchanged pattern, $3Y$ to $c$ for deletion of the last block and $Z$ to each of $a,b$ for replacing the single by a double. For a last double add $2Y$ to each of $a,b$ for an unchanged pattern and $3Y$ to $b$ for replacement by a single. From empty add $4Rc$ to $a$ at $(1)$.
Indeed a specific next power has multiplier $4P$ on the opposite and $R-P$ on any adjacent face. For a specified nonzero final power there are two nonzero prior powers giving it by a nonzero turn on the same face. For zero there are three. Erasing a last single leaves its axis outside the new last axis. These observations prove the recurrence by induction, including independence from the specified powers. Remove first hits at each step and divide their coefficients by the current denominator. Each hit ends by appending a single or completing a double. Hence the preceding face law is a point mass for a single and uniform on the pair for a double.

\section{Choosing separated mass}
For a nonempty pattern let $l(w)$ be its letter length, let $s,b$ count its ones and twos and put $m_w=\frac32\,12^s18^b$. Choose a single geodesic normal word for each cube as follows. Before reduction, regard words differing by interchanges of neighboring opposite faces as the same trace. Among traces of minimum length use the first in an order invariant under common left and right concatenation.

For clarity, one such order compares length, then the tuple of projected strings on pairs of dependent letters in a fixed order, each string ordered by length and then lexicographically. Letters are dependent if they are on the same or adjacent faces. Include individual letter strings as well. The projections distinguish traces. Indeed the first letter of one string representing the trace can be moved to the front of another with the same projections, as all preceding letters before its first occurrence there must commute with it. Cancel it and proceed by induction. The order is invariant as claimed since each projection is a string homomorphism. A minimum length trace reduces only by commuting letters, and has exactly one normal form. Every trace factor of a chosen trace is chosen for its own cube, since replacement by a better trace would improve the whole.

Let $r_w$ be the fraction chosen among the $m_w$ words of pattern $w$. Let $w^-$ delete one terminal letter, changing a final 2 to a 1, and let $\vphantom{w}^-w$ delete one initial letter similarly. Both ways of deleting an end letter from a double are allowed. We have
\begin{equation}\label{lp}
 0\le r_w\le1,\qquad r_w\le r_{w^-},\quad r_w\le r_{{}^-w},
 \qquad\sum_{l(w)=j}m_w r_w=S_j ,
\end{equation}
where $r_\varnothing=1$ and $S_j$ is the number of cube positions at distance $j$. For the inequalities take a uniform word and, in a double, delete a uniform one of its two end letters. The shorter pattern has a uniform word, and the chosen event implies that the shorter word is chosen.

At length 15 call an unchosen word eligible if some terminal letter can be deleted leaving a chosen word. Its fraction in the pattern is at least $r_{w^-}-r_w$ by the same random deletion. Choose one witnessing terminal move for each eligible word. At a fixed endpoint each of the 18 moves can witness at most one word, since the move determines the predecessor cube and its chosen trace. In particular there are at most six such words per final axis.

For a pattern $w$ of length at most ten count the endpoints for which every shortest normal word has pattern $w$, and those for which at least one does. Denote the counts by $u_w,c_w$. A second enumeration retains the pattern in each sorting record and looks only at records of minimum length per endpoint. Regardless of the choice between tied traces,
\begin{equation}\label{box}
 \ell_w=u_w/m_w\le r_w\le c_w/m_w=h_w .
\end{equation}
For longer patterns put $\ell_w=0,h_w=1$. The sharper bounds in \eqref{box} let the census constrain the later stopped distribution through \eqref{lp}.

\section{Three rational certificates}
Use the squared norm $|q|_*^2=6\sum_f q_f^2$ for a vector of face masses. For a hit let $q$ be the scheduled face law. It is a row of $Q$ for a single, or the mean of two opposite rows for a double. Accordingly
\[
 |q|_*^2\le L_w=
 \begin{cases}1.217&\text{last single},\\1.1475&\text{last double}.\end{cases}
\]
The exact values are $6(r^2+(1-r)^2/4)$ and $6(r^2/2+(1-r)^2/4)$. The inner product with any other hit law is at most the corresponding $L_w$. For a single this follows by Cauchy--Schwarz. For a double, its inner product with either constituent row is its squared norm, and a row on another axis gives a smaller value by subtracting the squared difference of the two pair means divided by two.

\begin{lemma}\label{extension}
At a fixed endpoint, assign each eligible word mass $x_j\ge0$ with its true scheduled law $q_j$. Then
\[
 \left|\sum_j x_j q_j\right|_*^2\le 18(1.012)\sum_j x_j^2 .
\]
\end{lemma}
\begin{proof}
Before applying $Q$, the mass on each axis is $h_a$, the sum of at most six $x_j$. The axis-symmetric part after applying $Q$ has squared norm at most $3\sum h_a^2\le18\sum x_j^2$ by contraction. For the antisymmetric part, only singles contribute and their witnessing move is on the actual single face. Thus the difference $\Delta_a$ on an opposite pair is the difference of two sums of at most three terms each. Nonnegativity gives $\Delta_a^2\le3\sum_{j\text{ on }a}x_j^2$. The squared norm after applying $Q$ is $3r^2\sum\Delta_a^2$. Add the orthogonal parts and use $r^2/2<.012$.
\end{proof}

Let $n$ be the target time and $\varepsilon$ the desired bound. For each row in the table below take the indicated $\alpha$ and use
\begin{align*}
 (\theta_0,\ldots,\theta_7)&=(716,137,84,34,17,7,3,2)/1000,\\
 C_i&=\frac{N B_{n-15-i}^2}{4\varepsilon\theta_i},\quad
 c_{iw}=C_iL_w,\qquad e_i=18(1.012)C_i .
\end{align*}
From each chosen hit at time $15+i$ keep mass $u_{iw}$ per word, and from each eligible hit keep $x_{iw}$ per word, where
\[
 u_{iw}=\min(p_{iw},\alpha/(2c_{iw})),\qquad
 x_{iw}=\min(p_{iw},(1-\alpha)/(2e_i)).
\]
Keep the actual conditional face law. Evolve this subprobability to time $n$. Denote its density under the uniform product law by $H$, its mean by $a$ and variance by $V$. We obtain
\begin{align}
 a-V/(4\varepsilon)&\ge\sum_{i,w:\,l(w)=15} m_w
      \left\{r_w A_{iw}+(r_{w^-}-r_w)E_{iw}\right\},\label{credit}\\
 A_{iw}&=u_{iw}-c_{iw}u_{iw}^2,\qquad
 E_{iw}=(1-\alpha)x_{iw}-e_i x_{iw}^2.\notag
\end{align}
Indeed, after dividing by $4\varepsilon$, bound the variance of the sum by the sum of the individual variances divided by their shares using Cauchy--Schwarz. For time $15+i$ apply Lemma~\ref{power} to the centered density and bound its initial variance by its second moment. This charges $C_i$ times the sum over endpoints of squared face norms. Indeed a face mass vector $q$ at one endpoint contributes $N|q|_*^2$ to the second moment of the joint density. A chosen word is unique at its endpoint. Its cross term against eligible masses costs at most $2c_{iw}u_{iw}\sum_j x_j\le\alpha\sum_j x_j$. Lemma~\ref{extension} handles the remaining square. The credits are nonnegative, so the lower count for eligible words suffices.

Write $b_w$ for the coefficients on the right of \eqref{credit} on the 2582 nonempty patterns through length 15. Divide each sphere equation by $\sum_{l(w)=j}m_w$ and denote the system by $Ar=s$, writing $r$ for the vector of fractions here. Write $Fr\le0$ for the nonempty deletions. Given equality prices $y$ and deletion prices $z\le0$, put $t=b-A^ty-F^tz$. Then
\begin{equation}\label{dual}
 b^t r\ge y^t s+\sum_w\min(\ell_w t_w,h_w t_w)=:\beta
\end{equation}
by \eqref{box} and $z^t Fr\ge0$. The files \texttt{dual46}, \texttt{dual50} and \texttt{dual55} supply 15 equality prices followed by the nonzero deletion prices, scaled by $10^{15}$. Linear programming was used to find the prices. The verifier \texttt{certify.py} checks the inequalities and computes $\beta$ with rational arithmetic.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$n$&$\varepsilon$&$\alpha$&Nonzero deletion prices&$\lfloor10^{12}\beta\rfloor$\\\midrule
46&.249&.33&1200&751529021213\\
50&.212&.16&1295&789168628762\\
55&.184&.04&840&817054382719\\\bottomrule
\end{tabular}
\end{center}
In all three rows $a-V/(4\varepsilon)>1-\varepsilon+10^{-5}$. The full density of the switched walk dominates $H$. By Cauchy--Schwarz its mean shortfall is at most
\[
 \E(1-H)_+\le \tfrac12(1-a+\sqrt{(1-a)^2+V}).
\]
Indeed $2\varepsilon-(1-a)>0$ and
\[
 (2\varepsilon-(1-a))^2-((1-a)^2+V)>4\varepsilon\cdot10^{-5}.
\]
The sum of the two nonnegative square roots is at most $4\varepsilon$, so the shortfall bound is below $\varepsilon-5\cdot10^{-6}$. This absorbs the coupling cost and proves Theorem~\ref{main}.

\section{Checks and remaining gap}
The checker \texttt{certify.py} uses \texttt{hitlaw.py} for the stopped pattern probabilities. Removing the stopping boundary, \texttt{compare.py} checks 74,977 reachable pattern and time combinations from 2 through 20 against the separate generating functions of \cite{memory}, including the scheduled face after reversal. The signed computation in \texttt{deficit.cpp} checks the total number of words of every type and supplies the continuation minima for \eqref{gain}. The spectral input and the sphere counts beyond ten remain external.

Write $R_n$ for the residual in \eqref{cost}. By the bounds on $B+C$ and the coupling charge, if $d_{19}>1/4$ then $R_{19}>.178211$. Conversely $R_{19}\ge.222246$ would suffice for that strict inequality by the lower bound on $P$. At twenty, $R_{20}\le.231722$ would suffice for $d_{20}<1/4$. A first crossing at twenty also requires exclusion of move eighteen, since marginal monotonicity was never assumed. The missing estimates concern how much additional load falls on the same endpoints as the local neighborhoods. Return counts at the identity alone do not supply them.

\noindent The \href{https://github.com/long-mathematics/rubiks-cube-analysis/tree/bac637534cd976be137ee0a16e45a917c99992ff/checks/mixing}{verification files} are archived with the paper.

\paragraph{Acknowledgment of AI assistance.}
OpenAI Codex developed the arguments and verification code, performed the calculations and drafted the manuscript.
A second pass with Codex checked the arguments and computations and revised the text.
\begingroup\small\raggedright

\endgroup
\end{document}